\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{124B5F}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spectral quantization and the critical transition for generalized Hilbert matrices},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cc}{\mathrm{c.c.}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\arcosh}{arcosh}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\CalC}{\mathcal C}
\newcommand{\sinc}{\operatorname{sinc}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{ink}\LARGE\bfseries Spectral quantization and the critical transition\\[4pt]for generalized Hilbert matrices\par}
\medskip
{\large Sultan Zhanakhmetov}\par
\smallskip
{\small Second version}\par
\end{center}
\begin{abstract}
For the matrix $(1/(j+k+\alpha))_{0\le j,k<n}$ with fixed
$\alpha\ge1/2$, we give an implicit gamma-phase formula for the
$k$th largest eigenvalue. Writing $N=n+(\alpha-1)/2$, the error
is $O_{\alpha,A}(kN^{-2}(\log N)^{-2})$ uniformly for
$1\le k\le A\log N$ for every fixed $A>0$.
A uniform estimate for the determinant through
zero frequency gives a normalized limit $\sin x/x$ for $\alpha>1/2$
and $\cos x$ for $\alpha=1/2$. We locate the individual roots by a
real-variable argument using the log-concavity of individual factors. A Barnes $G$-function formula identifies the oscillatory
coefficient, the constant below the threshold and the Laurent data at
the threshold. For a fixed relative spectral-norm tolerance $0<\varepsilon<1$, we use
only the first phase root to compute a threshold phase. Its integer
part equals the numerical rank for all but $O_{\alpha,\varepsilon}(\log X)$ matrix sizes $n\le X$.
\end{abstract}

\section{The quantization rule}
Let $\alpha\ge1/2$ be fixed and put
\[
 H_{n,\alpha}=\left(\frac1{j+k+\alpha}\right)_{j,k=0}^{n-1},\qquad
 D_n(\alpha,\beta)=\det(I_n-(\beta/\pi)H_{n,\alpha}).
\]
Order the eigenvalues as $\lambda_{1,n}\ge\cdots\ge\lambda_{n,n}$,
counting multiplicities. Write
\[
 b=\alpha-\tfrac12,\quad \sigma=(\alpha-1)/2,\quad N=n+\sigma,\quad L=\log N,\quad
 a_{k,n}=\pi^{-1}\arcosh(\pi/\lambda_{k,n}).
\]
Section~\ref{op} proves $0<\lambda_{k,n}<\pi$. Use the analytic logarithm
of $\Gamma$ in the right half-plane which is real on the positive axis. Set
\begin{align}
 \vartheta(a)&=3a\log2+\Im\big(\log\Gamma(1+ia)-2\log\Gamma(1/2+ia)\big),\nonumber\\
 \theta_\alpha(a)&=\begin{cases}
 \vartheta(a),& b=0,\\
 \vartheta(a)-\pi/2+\Im\big(\log\Gamma(1+ia)-\log\Gamma(b+ia)\big),& b>0 .
 \end{cases}\label{phase}
\end{align}
The choice of a continuous phase fixes the numbering of the roots.

\begin{theorem}[Implicit quantization]\label{main}
Fix $A>0$ and $a_0>\pi A$. For all sufficiently large $n$ and
every integer $1\le k\le\lfloor A L\rfloor$, the equation
\begin{equation}\label{rule}
 L\widehat a+\theta_\alpha(\widehat a)=(k-\tfrac12)\pi
\end{equation}
has exactly one solution $\widehat a=\widehat a_{k,n}$ in $(0,a_0)$.
The corresponding eigenvalues are simple. Uniformly in this range,
\begin{align}
 a_{k,n}&=\widehat a_{k,n}+O_{\alpha,A}(N^{-2}L^{-1}),\nonumber\\
 \lambda_{k,n}&=\pi\sech(\pi\widehat a_{k,n})
                  +O_{\alpha,A}(k N^{-2}L^{-2}).\label{est}
\end{align}
\end{theorem}

In particular the eigenvalue error is $O_{\alpha,k}(N^{-2}L^{-2})$
for fixed $k$ and $O_{\alpha,A}(N^{-2}L^{-1})$ throughout the window.
For the ordinary Hilbert matrix the equation reduces to
\begin{equation}\label{ordinary}
 \widehat a\log(8n)+
 \Im\big(2\log\Gamma(1+i\widehat a)-3\log\Gamma(1/2+i\widehat a)\big)=k\pi .
\end{equation}
It requires only a scalar root. At $n=3200$ the absolute errors for
$k=1,2$ are approximately $8.1\cdot10^{-10}$ and $1.5\cdot10^{-9}$.
The expansion in inverse logarithms in Section~\ref{expansion} displays
the dependence on the shift but can be inaccurate at these sizes.

\paragraph{Context.}
For $0<t<1$ fixed, Widom's counting law \cite{W,Fed,St} gives
\[
 \lim_{n\to\infty}
 \frac{\#\{j:\pi t<\lambda_{j,n}<\pi\}}{\log n}
 =\frac{\arcosh(1/t)}{\pi^2}.
\]
We use the normalization in \cite[(1)]{St}. This limit alone gives no
fixed-index estimate when $t$ approaches one. The result of de Bruijn
and Wilf \cite{BW}, in the indexing of \cite[(3)]{St}, gives
$\lambda_{1,n}$ at $\alpha=2$ as
$\pi-\pi^5/(2\log^2 n)+O(\log\log n/\log^3 n)$.
For the different matrix $(1/(\max(j,k)+1))$, \v Stampach
\cite[Theorem 3 and (40)--(42)]{St} obtains a shift $\gamma+6\log2$
and a fifth-order term involving $\zeta(3)$ for the norm. Here the
ordinary Hilbert matrix has shift $\gamma+9\log2$. We retain the
unexpanded phase to estimate the individual eigenvalues.

\paragraph{Determinant asymptotics.}
Fedele and Gebert \cite{FG} obtained the leading logarithmic term for
a class of Hankel determinants for $|\beta|<1$. Gebert and Poplavskyi
\cite[Theorem 1.4]{GP} obtained the exponent $-3/8$ at
$(\alpha,\beta)=(1/2,1)$. Otte \cite[Theorems 1.1 and 1.2]{Otte}
treated $\alpha\ge1/2$ off the cut $[1,\infty)$ with an $O(1)$
remainder in the logarithm and gave a separate threshold estimate
with remainder $o(\log n)$. In particular the exponent for $\beta<-1$
is already covered by Otte: writing $d=1+i u$ gives
$\lambda(d)=1/8+u^2/2$ in our notation. Formula \eqref{below}
identifies the multiplicative constant. For a related family with
coupled parameters and a regime with edge eigenvalues, see Gebert and
K\"uttler \cite{GK}.

A sum of competing leading terms also occurs in generalized
Fisher--Hartwig asymptotics. See the conjecture of Basor and Tracy
\cite{BT} and its nondegenerate Toeplitz case proved by Deift, Its
and Krasovsky \cite{DIK}. A closer continuous analogue is Widom's
analysis of truncated Wiener--Hopf operators with two simple zeros
\cite{WH}. These comparisons concern the form of the asymptotics.
We derive \eqref{two} directly for the finite Hilbert matrix,
with control as the two real zeros merge.

\paragraph{Relation to the earlier paper.}
The author's preprint \cite{Z} treats the oscillatory determinant at
fixed positive frequency and the endpoint separately. In particular,
its Theorem 1.1 does not assert uniformity towards the threshold.
We adapt and reproduce the underlying operator arguments of
\cite[Sections 2--5 and 7]{Z} with explicit uniform estimates.
The key step here is evaluation at a moving spectral zero. One
weight used at fixed frequency fails at zero. We give two estimates,
one for the determinant and one for its phase, and explain why the
latter alone would leave the first root unaccounted for.

Section~\ref{barnes} derives the special-function identities.
Section~\ref{op} contains the operator proof, including the
spectral representation and the positive-factor normalization.
Sections~\ref{transition} and \ref{zeros} prove the transition and
Theorem~\ref{main}. Section~\ref{ranksec} derives the numerical
rank from one phase root and compares it with the bound of Beckermann
and Townsend. All compact frequency intervals in the operator
estimates are real. We do not assert uniformity in $\alpha$ or as $A\to\infty$.

\section{One coefficient on both sides of the threshold}\label{barnes}
Use $c=1/2$ and the Barnes function $G$ normalized by $G(1)=1$,
$G(z+1)=\Gamma(z)G(z)$. To specify the normalization uniquely, on
$u>0$ we use
$\log G(u)=(u-1)\log\Gamma(u)+\zeta'(-1)-\zeta'(-1,u)$
and analytic continuation to the right half-plane. Put
\[
 P(x)=G(x/2)G((x+1)/2),\qquad
 [U]_d(x)=U(x+d)U(x-d),\qquad
 \lambda(d)=-3/8+d-d^2/2 .
\]
In $|\Re d|<2$ define
\begin{align}
 \mathcal E_\alpha(d)
 &=\frac{2^{b-11/8-d^2/2}}{\pi}
 \left(\frac{1-\cos\pi d}{d^2}\right)^{1/4}
 \frac{[P]_d(5/2)^2}{[P(1)P(2)]^{3/2}}\nonumber\\
 &\hspace{8mm}\cdot
 \frac{P(1/2)P(3/2)}{P(\alpha)P(\alpha+1)}
 \frac{[P]_d(b+2)}{[P]_d(2)\sqrt{[G]_d(2)}},\label{even}\\
 \CalC_\alpha(d)&=\mathcal E_\alpha(d)
 \frac{2^{3d}\Gamma(1+d)\Gamma(d)}
 {\Gamma(1/2+d)^2\Gamma(b+d)}.\label{Barnes}
\end{align}
The quotient at zero in \eqref{even} is $\pi^2/2$. All roots there
are continued from positive values at $d=0$ since the factors are
nonvanishing in the strip. In particular $\mathcal E_\alpha$ is even
and positive on the imaginary axis. Equation \eqref{Barnes} gives a
meromorphic function. Its argument at $d=ia$, $a>0$, is precisely
\eqref{phase} modulo $2\pi$, by $\Gamma(ia)=\Gamma(1+ia)/(ia)$.
For $b=0$ cancel the common gamma factors first.

\subsection{Evaluation of the regularized integral}
For an exponentially decaying function $w$ on the positive half-line,
Lipschitz at zero, and a scalar $f_0$, write
\begin{align}
 Q_w&=\tfrac12\int_0^\infty t w(t)^2\dd t,\qquad
 J_b(w)=\int_0^\infty w(t)\frac{e^{-bt}-1}{1-e^{-t}}\dd t,\nonumber\\
 {\cal L}_b(w,f_0)&=w(0)(\log4+\gamma)+
 \int_0^\infty\left(\frac{w(t)}{2\sinh(t/2)}
 -\frac{w(0)\ind_{(0,1)}(t)}t\right)\dd t
 +f_0/4+Q_w+J_b(w).\label{reg}
\end{align}
Here $\gamma$ is Euler's constant. For $0<\Re d<2$ take
\[
 w_d(t)=\frac{\cosh(t/2)-\cosh((1-d)t)}{t\sinh t},
 \qquad w_d(0)=\lambda(d).
\]
\begin{lemma}\label{mel}
For $0<\Re d<2$,
$\exp{\cal L}_b(w_d,\log(1-\cos\pi d))=\CalC_\alpha(d)$,
using the logarithm real on $(0,2)$.
\end{lemma}
\begin{proof}
It suffices to work with $0<d<1$ and use analyticity. Set $q=e^{-t}$,
$X=q^c(1+q)$, $Y=q^d+q^{2-d}$ and $Z=(q^b-1)(1+q)$.
Then $tw_d=(X-Y)/(1-q^2)$. Combining the three integral terms
before subtraction gives the kernel
\[
 F(t)=\frac{3X^2/2-2XY+Y^2/2+Z(X-Y)}{(1-q^2)^2}
 =\frac{\sum_j c_jq^{x_j}}{(1-q^2)^2}
\]
against $\dd t/t$. Thus $F(0)=\lambda(d)$ and
$\sum c_j=\sum c_jx_j=0$. For $\Re s>2$,
\[
 M(s)=\Gamma(s)^{-1}\int_0^\infty t^{s-1}F(t)\dd t
 =2^{-s}\sum_j c_j\{\zeta(s-1,u_j)+(1-u_j)\zeta(s,u_j)\},
 \quad u_j=x_j/2 .
\]
This follows by summing $(m+1)e^{-2mt}$. Subtraction of
$F(0)\ind_{(0,1)}$ gives $M(0)=F(0)$ and
$M'(0)=\gamma F(0)+\int_0^\infty(F(t)-F(0)\ind_{(0,1)}(t))\dd t/t$.
The Hurwitz identities \cite{DLMF,Adam}
\[
 \zeta'(-1,u)+(1-u)\zeta'(0,u)
 =\zeta'(-1)-\log G(u)+(u-1)\log(2\pi)/2
\]
therefore give
$\exp{\cal L}_b=2^{\lambda(d)}(1-\cos\pi d)^{1/4}\prod_jG(u_j)^{-c_j}$.
For clarity the four contributions to this product are
\[
\begin{array}{c|l}
3X^2/2 &[P(1)P(2)]^{-3/2}\\
-2XY &[P(c+d)P(c+2-d)]^2\\
Y^2/2 &[G(d)G(2-d)]^{-1/2}\\
Z(X-Y)&
\displaystyle\frac{P(c)P(c+1)P(b+d)P(b+2-d)}
 {P(b+c)P(b+c+1)P(d)P(2-d)} .
\end{array}
\]
Use $P(x+2)=2^{1-x}\sqrt\pi\,\Gamma(x)P(x)$ on the factors at
$c+d,b+d,d$, and $G(2+d)=\Gamma(1+d)^2G(d)/d$.
Collecting the powers of two and the gamma factors yields
\eqref{even}--\eqref{Barnes}. Analyticity of the integral follows from
uniform exponential bounds on compact subsets of the strip.
\end{proof}

\subsection{Continuation of the coefficient}
For $|\Re d|<1$ put
\[
 v_d(t)=\frac1t\left(\frac{e^{-3t/2}}{1-e^{-t}}-
 \frac{2\cosh(dt)}{e^{2t}-1}\right),\quad
 f_d=\log\frac{1-\cos\pi d}{4d^2},\qquad
 B(d)=\frac{\Gamma(\alpha)\Gamma(2d)}{\Gamma(c+d)^2\Gamma(b+d)}.
\]
Here $v_d$ is extended evenly from $t>0$. The logarithm is continued from $d=0$. The following identity
continues only a coefficient. Uniformity of the determinant requires
a separate argument.
\begin{lemma}\label{bridge}
As a meromorphic identity in this strip,
\begin{equation}\label{bridgeeq}
 \CalC_\alpha(d)=(c+d)B(d)\exp\left(
 {\cal L}_b(v_d,f_d)+\int_0^\infty v_d(t)(e^{-ct}-e^{-dt})\dd t\right).
\end{equation}
\end{lemma}
\begin{proof}
For $0<d<1$, write $w_d=v_d+u$, where $u(t)=(e^{-ct}-e^{-dt})/t$.
The contribution of $u$ to the first two terms of \eqref{reg} is
$(d-c)\log4-\log\Gamma(c+d)$. Indeed its derivative is
$\log4-\psi(c+d)$ by the digamma integral and
$\int_0^\infty(\ind_{(0,1)}-e^{-t})\dd t/t=\gamma$, and its value at
$c$ vanishes. Likewise differentiation gives $J_b'(u)$, with respect
to $d$, equal to $\psi(d)-\psi(b+d)$, so that
\[
 J_b(u)=\log\frac{\Gamma(\alpha)\Gamma(d)}{\sqrt\pi\,\Gamma(b+d)}.
\]
The change of the scalar term is $\frac12\log(d/c)$ and Frullani's
integral gives $Q_u=\frac12\log((c+d)^2/(4cd))$. The cross term is
the last integral in \eqref{bridgeeq}. Combine these evaluations using
$2c=1$ and duplication of $\Gamma(2d)$. Analytic continuation applies
since the defining integrals on the right converge locally uniformly
after subtraction at the origin. For precision, multiply both sides
by $d$ before continuing. In the gamma factor on the right use
\[
 d(c+d)\Gamma(2d)=\tfrac14\Gamma(2+2d).
\]
This removes the apparent obstruction at $d=-1/2$ as well as the pole
at zero. The inverse gamma factors are entire, and
$\Re(2+2d)>0$ on the full strip. On the left,
$d\Gamma(1+d)\Gamma(d)=\Gamma(1+d)^2$.
Thus both regularized sides are holomorphic on $|\Re d|<1$.
Their equality on $(0,1)$ proves the claimed meromorphic identity.
\end{proof}

\section{Uniform operator estimates}\label{op}
\paragraph{Dependence on earlier arguments.}
The proof below includes all the operator estimates used here.
Lemmas~\ref{waves}, \ref{tail} and \ref{inverse} follow the proofs of
\cite[Lemmas 4.1, 4.2 and 5.1]{Z}, respectively. The wave estimate
is independent of the symbol parameter. For the other two lemmas we
track common bounds for the entire family of symbols, including the
endpoint. The stronger weight in \cite[Section 7.1]{Z} was used there
at zero. Here we apply it on a closed interval. The additional step is
Lemma~\ref{moving}, which evaluates the tail at a moving frequency
without losing a factor $1/a$ at the origin. The pointwise trace
calculation is included to fix the normalization of the determinant.

Throughout this section $\alpha\ge1/2$ is fixed, $b=\alpha-1/2$,
$c=1/2$, $\sigma=(\alpha-1)/2$, $N=n+\sigma$, $L=\log N$.
Take $\beta=\cosh(\pi a)$, $0\le a\le a_0$, and set
\[
 \kappa=a^2/2-3/8,\qquad
 M=\begin{cases}1+\min(L,1/a),&b>0,\\1,&b=0,\end{cases}
 \qquad 1/0=+\infty .
\]
Implicit constants may depend on $\alpha,a_0$. In a sum of conjugate
terms the value at zero always denotes the joint limit.
\begin{theorem}\label{uniform}
Uniformly on the indicated closed interval,
\begin{equation}\label{two}
 N^{-\kappa}D_n(\alpha,\cosh\pi a)
 =2\Re\{\CalC_\alpha(ia)e^{iaL}\}+O(N^{-2}M).
\end{equation}
For each fixed real $\beta<1$, independently of this uniform estimate,
\begin{equation}\label{below}
 D_n(\alpha,\beta)\sim\CalC_\alpha(d) N^{\lambda(d)},\quad
 d=\begin{cases}\arccos(\beta)/\pi,&-1\le\beta<1,\\
 1+i\arcosh(-\beta)/\pi,&\beta<-1.\end{cases}
\end{equation}
\end{theorem}
We prove the operator estimates here, using Section~\ref{barnes} only
to express the resulting scalar integrals in closed form.
\subsection{Removing the two zeros}
We use the Fourier convention $\widehat u(x)=\int_\R e^{ixt}u(t)\dd t$.
Put $c=1/2$, $\Delta_a=a^2+c^2$, $y=x^2$ and
\begin{equation}\label{split}
 g(x)=1-\beta\sech(\pi x),\qquad
 h(x)=g(x)\frac{x^2+c^2}{x^2-a^2},\qquad m=h^{-1},\quad f=\log h .
\end{equation}
The removable value is $h(a)=\pi \Delta_a\tanh(\pi a)/(2a)$ for $a>0$, with limit $\pi^2/8$ at $a=0$. The functions
$h,m$ are bounded above and bounded away from zero. All three functions
$h,m,f$ are smooth in $u=(x^2+c^2)^{-1}$ on $[0,4]$, by evenness at
$x=0$ and flatness of the hyperbolic secant at $u=0$.

To see uniformity, write $S(z)=\sinh(z)/z$, $S(0)=1$. Then
\[
 h(x)=\frac{\pi^2(x^2+c^2)}{2\cosh(\pi x)}
 S(\pi(x+a)/2)S(\pi(x-a)/2).
\]
This is jointly smooth and strictly positive on compact rectangles,
even in $x$ and analytic near $x=0$. For $\Delta_a u\le1/2$ use
$h=(1-\beta\sech(\pi x))/(1-\Delta_a u)$ instead. Every fixed derivative
of the secant factor in $u$ is flat at zero. Compactness thus gives
common positive lower bounds for $h,m$ and common $C^r[0,4]$ bounds
for all three functions for every fixed $r$.
\subsection{Spectral representation from the Wilson integral}
We include the derivation to fix all normalizations, including the
endpoint, in the diagonalization of Kalvoda and \v S\v tov\'i\v cek
\cite[Theorem 3 and Section 4.1]{KS}. Our classical special-function
input is the degree-zero Wilson integral \cite[Section 18.25]{DLMF}.
For $u_j>0$ it reads
\[
 \frac1{2\pi}\int_0^\infty
 \left|\frac{\prod_{j=1}^4\Gamma(u_j+ix)}{\Gamma(2ix)}\right|^2\dd x
 =\frac{\prod_{j<k}\Gamma(u_j+u_k)}{\Gamma(\sum_j u_j)} .
\]
Dividing by $\Gamma(u_4)^2$ and letting $u_4\to\infty$ gives the
three-factor integral with right side $\prod_{j<k\le3}\Gamma(u_j+u_k)$,
by Stirling's formula and $|\Gamma(u+ix)|\le\Gamma(u)$. A single
parameter can be zero in either formula by dominated convergence:
near zero the possible singularity is bounded by a constant times
$x^2/(u_j^2+x^2)$ in the integrand, and at infinity Stirling gives a
common exponential majorant times a polynomial.

Define
\[
 p_m(y)=\frac{(c+ix)_m(c-ix)_m}{m!(\alpha)_m},\quad
 q_j(y)=\sum_{m=0}^j(-1)^m\binom jm p_m(y),\qquad y=x^2 .
\]
Use the measure $\mu_\alpha$ on $x>0$ with density
\begin{equation}\label{density}
 \frac{2x\tanh(\pi x)|\Gamma(b+\ii x)|^2}{\Gamma(\alpha)^2}
 =\frac1{2\pi|B_\alpha(x)|^2},\qquad
 B_\alpha(x)=\frac{\Gamma(\alpha)\Gamma(2\ii x)}
 {\Gamma(1/2+\ii x)^2\Gamma(b+\ii x)}.
\end{equation}
The equality follows from the duplication and reflection
formulas. The three-factor integral with parameters $c+m,c,b$
gives $\int p_m\dd\mu_\alpha=1$. Thus $\int q_j\dd\mu_\alpha=\ind_{j=0}$.
Since
$(y+c^2)p_m=(m+1)(m+\alpha)p_{m+1}-m(m+1)p_m$,
binomial substitution gives the symmetric recurrence $(y+c^2)q_j=(M_\alpha q)_j$, where
\begin{equation}\label{jac}
 (M_\alpha u)_j=d_j(u_j-u_{j+1})+d_{j-1}(u_j-u_{j-1}),
 \qquad d_j=(j+1)(j+\alpha),\quad d_{-1}=0 .
\end{equation}
Symmetry now gives orthonormality. Indeed, taking the inner product
of the recurrence for $q_j$ with $q_l$ and moving $y+c^2$ to the
second factor determines row $j+1$ of the Gram matrix from rows $j,j-1$.
The identity matrix satisfies this recursion and has the required
first row. Completeness follows by even extension: if an $L^2$ function
is orthogonal to all $q_j$, the even extension of its product with the
density has all moments zero and an analytic Fourier transform near
the real axis by exponential decay. Fourier uniqueness gives zero.

Put $h_H(x)=|\Gamma(c+ix)|^2=\pi\sech(\pi x)$.
The four-factor integral with parameters $c+m,c,b,c$ gives
$\int h_H p_m\dd\mu_\alpha=m!/(\alpha)_{m+1}
=\int_0^1 t^m(1-t)^{\alpha-1}\dd t$.
Hence $\int h_H q_j\dd\mu_\alpha=1/(j+\alpha)$.
The matrix of $h_H$ commutes entrywise with the tridiagonal recurrence
by moving the polynomial factor under the integral. The array
$1/(j+l+\alpha)$ obeys this same identity: setting $s=j+l+\alpha$,
the difference of the two sides is
$(j-l)[(s+1)(1/s-1/(s+1))+(s-1)(1/s-1/(s-1))]=0$
when $s\ne1$, and the diagonal case is automatic. The first column
determines the array by the recurrence. This proves the spectral
representation. Since $0<h_H(x)<\pi$ almost everywhere, the strict
inequalities persist in every finite compression.

Let $P_n$ project onto the first $n$ coordinates and put $Q_n=I-P_n$.
Use the same symbols for functions and multiplication operators.
All compressed inverses and determinants act on the indicated ranges.
Multiplication by $y+c^2$ has matrix $M_\alpha$ in \eqref{jac}.

Its bounded inverse
$R_\alpha$ has entries
\begin{equation}\label{R}
 (R_\alpha)_{jl}=\sum_{k\ge\max(j,l)}d_k^{-1},\qquad 0\le R_\alpha\le4I.
\end{equation}
Indeed, for $u=R_\alpha e_l$ summation gives
$d_j(u_j-u_{j+1})=\ind_{j\ge l}$, and $u_j\to0$.

Summing the terminating series and applying Pfaff's transformation gives
\begin{equation}\label{gen}
 \sum_{j\ge0}q_j(x^2)z^j
 =(1-z)^{-1/2+\ii x}{}_2F_1(1/2+\ii x,b+\ii x;\alpha;z).
\end{equation}
For fixed $x>0$ the connection formula at $1$ gives two singular powers
$-1/2\pm\ii x$ with analytic factors. Subtracting their leading terms
leaves an integrable boundary derivative and hence coefficients $O(j^{-1})$.
The binomial formula yields
\begin{equation}\label{darboux}
 q_j(x^2)=j^{-1/2}\left(B_\alpha(x)j^{\ii x}
 +\overline{B_\alpha(x)}j^{-\ii x}+o(1)\right).
\end{equation}
Here and below the fixed-frequency formula is locally uniform on $x>0$.

\subsection{Two exact identities}
Put $F_n=\det(P_n hP_n)>0$, $K_n=Q_n m Q_n$, $E(y)=(y+c^2)^{-1}$,
and let $\Pi_n$ be projection onto polynomials in $y$ of degree $<n$
in $L^2(h\,d\mu_\alpha)$. Write $s_j=(R_\alpha)_{j0}$.
\begin{lemma}\label{rank}
For $r_n=(I-\Pi_n)E$ we have
\begin{equation}\label{rankform}
 D_n=\Delta_a F_n r_n(a^2),\qquad h r_n=Q_n K_n^{-1}Q_n s .
\end{equation}
\end{lemma}
\begin{proof}
The quotient $D_n/F_n$ is the determinant of compressed multiplication
by $1-\Delta_a E$ in the weighted space, by a change of Gram basis.
More precisely, write
$(y-a^2)q(y)=(y+c^2)(Uq)(y)-\Delta_a q(-c^2)$.
The polynomial map $U$ preserves each leading coefficient, hence is
unit triangular in the monomial basis.
Setting $y=a^2$ gives $(Uq)(a^2)=q(-c^2)$, so the remainder
on input $q$ is the function $-\Delta_a E(y)\,(Uq)(a^2)$. The rank-one determinant formula gives
$1-\Delta_a(\Pi_n E)(a^2)=\Delta_a r_n(a^2)$. Finally $P_nh r_n=0$ and $Q_nr_n=Q_ns$.
Multiplying by $m$ and compressing on the tail gives the second identity.
\end{proof}

\subsection{Scalar constants}
Set $b=\alpha-1/2$. For $t>0$ define
\begin{equation}\label{v}
 v(t)=\frac1t\left(\frac{e^{-3t/2}}{1-e^{-t}}
 -\frac{2\cos(at)}{e^{2t}-1}\right),\qquad v_0=v(0)=\kappa+\tfrac12 .
\end{equation}
Extend $v$ evenly. With Euler's constant $\gamma$, put
\begin{align}
 Q_v&=\frac12\int_0^\infty t v(t)^2\dd t,\qquad
 J_b=\int_0^\infty v(t)\frac{e^{-bt}-1}{1-e^{-t}}\dd t, \label{J}\\
 L_*&=v_0(\log4+\gamma)+\int_0^\infty
 \left(\frac{v(t)}{2\sinh(t/2)}-\frac{v_0\ind_{(0,1)}(t)}t\right)\dd t
 +\frac14\log\frac{\beta-1}{4a^2}+Q_v .\label{L}
\end{align}
The identity
\[
 v(t)=\frac{e^{-t}}t\left(\frac1{2\sinh(t/2)}
             -\frac{\cos(at)}{\sinh t}\right)
\]
gives $v(t)=v_0(1-t)+O(t^2)$ at $0+$, since the expression in
parentheses is $v_0t+O(t^3)$. This and exponential decay at infinity
give absolute convergence, with common bounds. At $a=0$ the
argument of the logarithm in \eqref{L} is interpreted as $\pi^2/8$.
Thus $L_*+J_b={\cal L}_b(v,f(0))$.
\subsection{Fourier transform of the positive factor}
The inverse transform of $f$ equals \eqref{v}. Indeed, factor
$\cosh(\pi x)-\cosh(\pi a)$ into two hyperbolic sines and cancel $x^2-a^2$.
Euler's products give factors at heights $2j$, $j\ge1$, shifted by
$\pm a$, and denominator factors at heights $j+1/2$, $j\ge0$.
For $t>0$ the inverse transform of $\log((x-u)^2+s^2)$ is
$-e^{-st-iut}/t$, by differentiation in $s$ and passage to infinity away
from $t=0$. Thus
\[
 tv(t)=\frac{e^{-t/2}}{1-e^{-t}}-e^{-ct}-\frac{2\cos(at)}{e^{2t}-1}.
\]
The product calculation is valid against compactly supported smooth tests
in $t>0$. Partial sums of logarithms of the normalized positive factors
are bounded by the corresponding full sums of at most linear growth.
The transformed series converge locally uniformly there.
Continuity at zero follows from $f\in L^1$, and $f(0)=\log((\beta-1)/(4a^2))$ with the continuous value $\log(\pi^2/8)$ at $a=0$.

\subsection{The constant for the positive determinant}
We first compute the constant with an $o(1)$ error. The scalar Schur complement below
will improve the remainder by a separate argument.
\begin{theorem}\label{pos}
For the positive multiplier in \eqref{split},
\begin{equation}\label{pos0}
 \log F_n=v_0\log n+L_*+J_b+o(1).
\end{equation}
\end{theorem}

The proof also gives, for a positive symbol $h$ with $f=\log h$
smooth in $u$ and zero at $u=0$, having an even exponentially decaying
inverse transform $v$ Lipschitz at zero, the same statement with
$f(0)/4$ (value at $x=0$) as the logarithmic term in \eqref{L}.
In this generalization $v_0=v(0)$. Only pointwise convergence is
needed here.
\subsubsection{Dependence of the trace on the shift}
\begin{lemma}\label{relative}
Let $U\in C^3[0,4]$, $U(0)=0$, and write $v_U$ for the inverse
Fourier transform of $U((x^2+c^2)^{-1})$. Then the difference below is
trace class and
\begin{equation}\label{trace}
 \Tr\big(U(R_\alpha)-U(R_{1/2})\big)
 =\int_0^\infty v_U(t)\frac{e^{-bt}-1}{1-e^{-t}}\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Each term of \eqref{R} is $d_k^{-1}w_kw_k^*$ with $w_k$ the vector
of $k+1$ initial ones followed by zeros. The series for the difference
converges in trace norm since
$\sum_{k\ge0}(k+1)|d_k(\alpha)^{-1}-d_k(1/2)^{-1}|<\infty$.
Truncating each series at $k<n$ gives operators $R_{\alpha,n}^D$
converging strongly by monotonicity and \eqref{R}. On the first $n$
coordinates this truncation is the inverse of $P_nM_\alpha P_n$, as
one sees by imposing $u_n=0$ in the difference equation.

Start with $U_s(u)=\log(1+(s^2-1/4)u)$, $0<s<1/2$. The difference
of the two functions of the truncations converges in trace norm by
expanding the logarithm and telescoping each difference of powers.
For fixed powers use strong convergence of the bounded factors and
their adjoints against trace-class operators. The majorant is geometric
with ratio $1-4s^2$. By the characteristic polynomial recurrence,
\[
 \det(I+(s^2-1/4)R_{\alpha,n}^D)=q_n(-s^2)/q_n(-1/4)=q_n(-s^2).
\]
At $x=-\ii s$ the two powers at $1$ in \eqref{gen} differ by
$2s\in(0,1)$. The leading one gives
\[
 q_n(-s^2)\sim
 \frac{\Gamma(\alpha)\Gamma(2s)}
 {\Gamma(1/2+s)^2\Gamma(b+s)}n^{s-1/2}.
\]
Taking the logarithm of the ratio gives
$\log(\Gamma(\alpha)\Gamma(s)/(\sqrt\pi\Gamma(b+s)))$.
On the right of \eqref{trace}, $v_{U_s}(t)=(e^{-t/2}-e^{-st})/t$ for $t>0$.
Differentiation gives $\psi(s)-\psi(b+s)$ by the digamma integral.
Both expressions vanish at $s=1/2$.

Both sides are continuous in the $C^3$ norm. Indeed, extend $U$ to
a compactly supported $C^3$ function with controlled norm by endpoint
Taylor polynomials and cutoffs. Its Fourier transform is bounded by
$C_1\|U\|_{C^3}(1+|t|)^{-3}$. Duhamel's formula bounds the trace norm
of the difference of the two operator exponentials by
$|t|\|R_\alpha-R_{1/2}\|_1$. On the right, the kernel is bounded and
$\|v_U\|_{L^1}\le C_2\|U\|_{C^3}$ by two integrations by parts and
$U(0)=0$. Comparing coefficients in the $C^3$-convergent expansion
of $U_s$ at $s^2-1/4=0$ proves \eqref{trace} for all positive powers
of $u$. Approximate the third derivative by polynomials and integrate
three times, preserving the initial data, to conclude.
\end{proof}

\subsubsection{The linear term at the reference shift}
Let $B$ denote multiplication by $f$ in the spectral basis at shift
$\alpha$. By Lemma~\ref{relative}, $\Tr P_nBP_n$ differs from its value
at $\alpha=1/2$ by $J_b+o(1)$. To compute that value, let
\[
 \sum_{m\ge0}p_m(x)z^m=(1+z^2)^{-1/2}e^{2x\arctan z},
 \qquad w(x)=\sech(\pi x).
\]
The identity $\int_\R e^{itx}w(x)\dd x=\sech(t/2)$ gives orthonormality
by integrating the product of two generating functions. Completeness
follows from exponential decay and uniqueness of the Fourier transform.
The recurrence $2xp_m=(m+1)p_{m+1}+mp_{m-1}$ identifies $(-1)^jp_{2j}$
with $q_j(x^2)$ for $\alpha=1/2$ by \eqref{jac}. The density in
\eqref{density} is then $2w$ on $x>0$. Write $b_j=\int_\R f p_{2j}^2 w\dd x$.

Integrating the product of the two series against $e^{itx}w(x)\dd x$
gives $[C_t(1-zu)-iS_t(z+u)]^{-1}$ with $C_t=\cosh(t/2)$ and
$S_t=\sinh(t/2)$. Set $u=r/z$ and extract the constant term in $z$.
The binomial series for small $r$, followed by continuation to $0<r<1$,
gives the diagonal generating function
\[
 \sum_{m\ge0}r^m\int_\R e^{itx}p_m(x)^2w(x)\dd x
 =K(r,t)=\big((1-r)^2+(1+r)^2S_t^2\big)^{-1/2}.
\]
Consequently
$\sum r^{2j}b_j=\int_0^\infty v(t)(K(r,t)+K(-r,t))\dd t$.
As $r\uparrow1$, the second kernel tends to $1/2$, contributing
$f(0)/4$. From the first integrand subtract
$v_0\ind_{(0,1)}(t)/\sqrt{(1-r)^2+t^2}$.
The remainder is bounded on $(0,1)$ uniformly near $r=1$ since
$v(t)=v_0+O(t)$ and
$K(r,t)^{-2}=(1-r)^2+t^2+O((1-r)t^2+t^4)$.
On $t\ge1$ integrability of $v$ suffices. With $\delta=-2\log r$
the subtracted integral is $v_0\log(4/\delta)+o(1)$. This proves
\[
 \sum_{j\ge0}e^{-\delta j}b_j
 =v_0\log(1/\delta)+L_*-\gamma v_0-Q_v+o(1).
\]

For clarity, the removal of smoothing does not require $b_j$ to be
positive. From $|f|\le C_1/(x^2+c^2)$ and \eqref{R} we get
$|b_j|\le C_2/(j+1)$. The measures $\sum_{j\ge1}b_j\delta_{j/n}$
have locally bounded variation on $(0,\infty)$. Every vague subsequential
limit $\nu$ satisfies
$\int(e^{-ut}-e^{-wt})\dd\nu(t)=v_0\log(w/u)$ for $u,w>0$.
The bound on $b_j$ controls both ends of these tests.
Differentiation and uniqueness of Laplace transforms give
$\dd\nu=v_0\dd t/t$. For the test $\ind_{(0,1)}(t)-e^{-t}$ the contribution
below $\eta$ is $O(\eta)$, that above $R>1$ is $O(e^{-R}/R)$, and the
variation within $\eta<1/2$ of the jump is $O(\eta+1/n)$.
The integral of the test against $\dd t/t$ is $\gamma$. Thus
\begin{equation}\label{lin}
 \Tr P_n B P_n=v_0\log n+L_*-Q_v+J_b+o(1).
\end{equation}

\subsubsection{The nonlinear correction}
We give details of the passage from finite sections to a half-line
convolution. Embed the sequence space isometrically in $L^2(\R)$ via
the normalized indicators of the intervals
$[\log((j+1)/(n+1)),\log((j+2)/(n+1)))$.
The range projections converge strongly to the identity by testing on
continuous functions of compact support. The projections $P_n,Q_n$
converge to the projections $P_-,P_+$ onto the negative and positive
half-lines. The embedded kernel of $R_\alpha$ is its matrix entry divided
by the square root of the product of the two interval lengths.
By \eqref{R} it tends almost everywhere to $e^{-|t-u|/2}$ and is
dominated by a constant times that function. This proves strong convergence
on compactly supported functions, hence everywhere, and Hilbert--Schmidt
convergence of the two off-diagonal blocks by square integrability on
opposite half-lines.

Both assertions carry over to $U(R_\alpha)$ for $U\in C^3[0,4]$, with
limiting Fourier multiplier $U((x^2+1/4)^{-1})$. For powers telescope
the commutator with $P_n$ and use strong convergence of both factors
and adjoints against Hilbert--Schmidt operators. For exponentials use
the series at fixed $t$ and
$\|[P_n,e^{itR_\alpha}]\|_2\le |t|\|[P_n,R_\alpha]\|_2$,
where $\|\cdot\|_2$ is the Hilbert--Schmidt norm. Then use the Fourier
extension argument in Lemma~\ref{relative}. Constant terms converge
through the range projections. Inverses of uniformly positive compressions
converge strongly on the corresponding ranges by adjoining the identity
on the complement and applying the resolvent identity.

With $P=P_n$, $Q=Q_n$, the derivative of
$\log\det(Pe^{sB}P)-s\Tr PBP$ is
\[
 \Tr\big(PBQe^{sB}P(Pe^{sB}P)^{-1}\big).
\]
The product of the off-diagonal blocks converges in trace norm.
For the remaining bounded inverse strong convergence suffices by
finite-rank approximation. The traces are uniformly bounded for
$0\le s\le1$ by the common $C^3$ bounds and positivity.
In the limit put $P=P_-$, $Q=P_+$, and let $V_\pm$ be convolution
by $v(t)\ind_{\{\pm t>0\}}$. With $A_\pm=e^{sV_\pm}$, one-sided support gives
\[
 QA_+A_-P(PA_+A_-P)^{-1}=QA_+P(PA_+^{-1}P).
\]
Let $\lambda,\eta$ be the convolution measures of $A_+,A_+^{-1}$,
including their unit atoms. In the trace the variables $x,z<0<y$
occur through $v(x-y)$ and the kernels at $u=y-z$, $t=z-x$.
Then $u,t\ge0$ and $0<y<u$, so the trace equals
$\iint v(u+t)u\dd\lambda(u)\dd\eta(t)$. The atom of $\eta$ is included
in full. The measures have finite absolute first moments by their
convolution series, justifying the integrations (or one can first
separate the identity term). Multiplication by the argument is a
derivation of convolution, hence
$(u\dd\lambda)*\dd\eta=suv(u)\ind_{u>0}\dd u$.
The limiting derivative is $2s Q_v$. Integrating on $[0,1]$ and
using \eqref{lin} proves Theorem~\ref{pos}.
\subsection{Centered asymptotics on the tail}
Put $X_j=j+\alpha/2$. In these coordinates
\begin{equation}\label{centers}
 d_j=(X_j+1/2)^2-\sigma^2,\qquad X_n-1/2=N .
\end{equation}
\begin{lemma}\label{waves}
For $j\ge n$ and $0<x\le2n^{1/8}$, with $n$ sufficiently large,
\begin{equation}\label{wave}
 q_j(x^2)=X_j^{-1/2}\left[B_\alpha(x)X_j^{ix}(1+E_j(x))+\cc\right],
 \quad
 |\partial_x^l E_j(x)|\le C_l X_j^{-2}(1+|x|)^5,\quad 0\le l\le5.
\end{equation}
Here $\cc$ denotes the complex conjugate of the preceding term.
The errors extend through zero with $E_j(-x)=\overline{E_j(x)}$.
\end{lemma}
\begin{proof}
Let $\mathcal L$ denote the left side of \eqref{jac} minus
$(x^2+1/4)u_j$. Fix $j$ and, for $k\ge j-1$, set
$L_k=\log(X_k/X_j)$. Use the real approximate solutions
\[
 p_k=X_k^{-1/2}\cos(xL_k),\qquad
 r_k=X_k^{-1/2}\frac{\sin(xL_k)}x
\]
with the continuous value at zero. For $u(X)=X^{-1/2}(X/X_j)^{ix}$
the differential expression $-X^2u''-2Xu'-(x^2+1/4)u$ vanishes.
Taylor expansion of the two shifts through degree three using
\eqref{centers} bounds the remaining difference by a constant times
\[
 |u''(X)|+X\sup|u'''|+X^2\sup|u^{(4)}|
\]
on $[X-1,X+1]$ at $X=X_k$. This comparison of the difference and
differential operators is independent of $x$ after cancellation of the
spectral term. Thus up to six $x$-derivatives are bounded by
$C_1 X_k^{-5/2}(1+|x|)^4(1+L_k)^6$ for $k\ge j$.
For the odd part divided by $x$ use $g(x)/x=\int_0^1 g'(tx)\dd t$
when $g(0)=0$. This leaves five derivatives for both columns.

Write $U_k$ for the matrix with rows $(p_k,r_k),(p_{k-1},r_{k-1})$.
For the exact transfer matrix $T_k$ of the recurrence put
$I+D_k=U_{k+1}^{-1}T_kU_k$. We have
\[
 |\det U_{k+1}|=
 \frac{|\sin(x\log(1+1/X_k))|}{|x|\sqrt{X_{k+1}X_k}}
 \asymp X_k^{-2}.
\]
The sinc factor is bounded away from zero, with bounded reciprocal
derivatives in its argument. Hence the entries of $U_{k+1}^{-1}$ and
their first five derivatives are $O(X_k^{3/2}(1+L_k)^6)$.
Only the first row of $T_k U_k-U_{k+1}$ is nonzero, and equals
$(\mathcal Lp_k,\mathcal Lr_k)/d_k$. Consequently
\[
 \|\partial_x^l D_k\|
 \le C_1 X_k^{-3}(1+|x|)^4(1+L_k)^{12},\qquad l\le5 .
\]
Summation gives $O(X_j^{-2}(1+|x|)^4)$, uniformly $O(n^{-3/2})$.
The product of inverse steps from infinity back to $j$ differs from
the identity by the same bound, including derivatives. Indeed on
$[-|x|,|x|]$ use the submultiplicative norm
$\sum_{l=0}^5\sup\|\partial^l\cdot\|/l!$, the Neumann series for each
inverse, and the exponential bound for the product. More explicitly,
denote this norm by $\|\cdot\|_*$ and put $D_k^*=(I+D_k)^{-1}-I$.
For large $n$, $\|D_k^*\|_*\le 2\|D_k\|_*$, so
\[
 \left\|\prod_{k=j}^m(I+D_k^*)-I\right\|_*
 \le \exp\left(2\sum_{k=j}^m\|D_k\|_*\right)-1 .
\]
The same bound applied to each tail proves convergence in $C^5$.
The order of the factors is increasing from left to right.

Choose limiting coordinates $(1,ix)^t$ in this basis and multiply the
solution by $X_j^{ix}$. At infinity it is $X_k^{-1/2+ix}+o(X_k^{-1/2})$
for fixed $x>0$, since the product starting at $k$ tends to the identity.
At $j$ the first row of $U_j$ gives the value
$X_j^{-1/2+ix}(1+E_j)$ with the stated bounds. The product construction
gives the conjugation symmetry also at zero. The solution and its conjugate
are independent for $x>0$. Their coefficients in $q$ are uniquely fixed
by \eqref{darboux}, since $x\log k$ visits every arc modulo $2\pi$
infinitely often. This proves the lemma.
\end{proof}

\subsubsection{The kernel of the reciprocal factor}
Let $k$ be the inverse Fourier transform of $m-1$. We split
\begin{equation}\label{W}
 m(x)-1=-\frac{\Delta_a}{x^2+c^2}+W(x),\qquad
 W(x)=\frac{(x^2-a^2)\beta}{(x^2+c^2)(\cosh(\pi x)-\beta)} .
\end{equation}
The singularities of $W$ at $\pm a$ are removable.
The cancellation is joint at $a=x=0$ by the two $S$ factors above.
All further zeros of $\cosh(\pi x)-\beta$ have imaginary part
$2j$, $j\in\mathbb Z\setminus\{0\}$. On each closed substrip
$|\Im x|\le\eta<1/2$, the bounds are uniform by compactness and
exponential growth of the denominator at infinity.
Its derivatives decay exponentially on the real line. By shifting the
contour for $W$ and transforming the rational term explicitly, $k$ is
continuous, even and smooth on each closed half-line with one-sided
derivatives. Each of these derivatives, including order zero, is
$O(e^{-\eta|t|})$ for any $0<\eta<1/2$.

For $j\ge n$ set
\[
 t_j=\log(X_j/N),\qquad \omega_j=1/X_j,\qquad w_j=1+t_j,\qquad
 \|u\|_w=\|wu\|_{\ell^2}.
\]
Here $w_j$ denotes a sequence weight, unrelated to the reference
density $w(x)$. Define the error matrix by
\begin{equation}\label{matrix}
 (K_n)_{jl}=\delta_{jl}+\sqrt{\omega_j\omega_l}\,k(t_j-t_l)+\mathcal E_{jl}.
\end{equation}
\begin{lemma}\label{tail}
The matrix $\mathcal E$ has operator norm $O(N^{-2})$ in both the
ordinary and weighted spaces. Moreover
\begin{equation}\label{column}
 |\mathcal E_{nn}|\le C_1\omega_n N^{-2},\qquad
 \|\mathcal E e_n\|_w\le C_1\sqrt{\omega_n}N^{-2}.
\end{equation}
\end{lemma}
\begin{proof}
For $l\ge j$ formula \eqref{R} gives
$(R_\alpha)_{jl}=X_l^{-1}+O(X_l^{-3})$.
Indeed $d_k^{-1}=(X_k+1/2)^{-2}+O(X_k^{-4})$ and the midpoint
rule applies on $[X_l,\infty)$. The leading term equals
$\sqrt{\omega_j\omega_l}e^{-|t_j-t_l|/2}$, as required by \eqref{W}.

For $W$ use a smooth even cutoff $\chi(x/n^{1/8})$ equal to one
for $|x|\le n^{1/8}$ and zero for $|x|\ge2n^{1/8}$.
The omitted operator is $O(N^{-p})$ for every fixed $p$ in both norms.
For the weighted assertion put $X=\operatorname{diag}(\log X_j)$ on
the full sequence space. The commutator $[X,R_\alpha]$ is bounded by
Schur's test with weights $X_j^{-1/2}$. Indeed, on the block where
the ratio of the larger $X_j,X_l$ to the smaller lies between $2^d$
and $2^{d+1}$ the normalized row sum is $O((1+d)2^{-d/2})$
by \eqref{R}. The bound holds also for $X$ truncated above.
Duhamel's formula as in Lemma~\ref{relative} gives
$\|[X,U(R_\alpha)]\|\le C_2\|U\|_{C^3[0,4]}$.
For the omitted part, written as a function of $(x^2+c^2)^{-1}$,
this last norm is smaller than any power of $N^{-1}$ since the
chain rule costs only polynomial factors against exponential decay.
Subtracting a scalar from $X$ does not change its commutator. Compressing
to the tail and using $w_j\ge1$ proves the claim, first with a truncated
weight and then by passage to the limit. It also gives \eqref{column}
for this part since $w_n=O(1)$.

In the remaining integral use \eqref{density} and Lemma~\ref{waves}.
After division by $\sqrt{\omega_j\omega_l}$ and even extension, the two
integrands against $W\chi\dd x/(2\pi)$ on $\R$ are
\begin{align*}
 &e^{ix\log(X_j/X_l)}(1+E_j(x))(1+\overline{E_l(x)}),\\
 &e^{ix\log(X_jX_l)}\frac{B_\alpha(x)}{B_\alpha(-x)}
 (1+E_j(x))(1+E_l(x)).
\end{align*}
The gamma quotient is smooth at zero after removal of its singularity.
Its derivatives have at most polynomial growth on the real line by
Stirling's formula. Terms with at least one error factor contribute
$O(N^{-2}(1+|t_j-t_l|)^{-5})$ by the direct bound and five integrations
by parts. Here one retains the polynomial frequency bounds in
\eqref{wave} under the exponentially decaying integral. For the second
phase use $\log(X_jX_l)\ge|t_j-t_l|$ for large $n$. Removing the
cutoff in the two leading terms costs an error of the same size.

The first leading integral is the desired transform of $W$. In the
reflected integral move the contour to $\Im x=5/4$.
At $x=i/2$ the pole of $W$ is canceled by a zero of
$B_\alpha(x)/B_\alpha(-x)$. Indeed the simple pole of $\Gamma(2ix)$
is divided by the double pole of $\Gamma(1/2+ix)^2$, and
$1/\Gamma(b+ix)$ can only increase the vanishing order.
At $x=i$ there is at most a simple pole. There are no other poles
in the strip, as is seen from \eqref{density} and \eqref{W}.
On the shifted line the quotient has at most polynomial growth and
$W$ decays exponentially. The residue and shifted integral are
$O((X_jX_l)^{-1})$. Since $X_jX_l=N^2e^{t_j+t_l}$ this suffices.
Indeed on $\Im x=5/4$ the real part of $\cosh(\pi x)$ is
negative and at $i$ its value is $-1$, so both bounds are uniform.
In particular the reflected part introduces no term of order $N^{-1}$.

Up to the negligible operator already estimated, we have proved
\[
 |\mathcal E_{jl}|\le C_3N^{-2}\sqrt{\omega_j\omega_l}
 (1+|t_j-t_l|)^{-5}.
\]
Conjugation by $w$ costs a factor at most $1+|t_j-t_l|$.
Schur's test with weights $\sqrt{\omega_j}$ now applies since
$\sup_j\sum_l\omega_l(1+|t_j-t_l|)^{-p}<\infty$ for $p>1$ by
comparison with the integral on the logarithmic cells. In detail, a cell
has length comparable to $\omega_l$ and diameter at most $2/N$.
Replacing $t_l$ by any point of that cell changes the summand's
decay factor by at most a fixed factor. After conjugation, the row
and column bounds therefore reduce to
$\int_{\mathbb R}(1+|s|)^{-4}\dd s$. For column $n$ the squared
weighted norm is bounded by a constant times
$N^{-4}\omega_n\sum_j\omega_j(1+t_j)^{-8}=O(N^{-4}\omega_n)$.
The diagonal bound follows directly, proving \eqref{column}.
\end{proof}

\subsection{Half-line inversion and the first correction}\label{schur}
Let $K$ be the compression to $[0,\infty)$ of convolution by $\delta_0+k$.
For a continuous function $u$ put $(S_Nu)_j=\sqrt{\omega_j}u(t_j)$,
$j\ge n$. We say that $u$ has exponential bounds if it is $C^2$ on
the closed half-line and $|u^{(l)}(t)|\le C_1 e^{-\eta t}$ for
$0\le l\le2$ and some $\eta>0$, with right derivatives at zero.

\begin{lemma}\label{inverse}
For functions $u$ with exponential bounds,
\begin{equation}\label{quad}
 \|K_n S_Nu-S_N Ku\|_w=O(N^{-2}),\qquad
 \|K_n^{-1} S_Nu-S_N K^{-1}u\|_w=O(N^{-2}).
\end{equation}
The constants and the lower cutoff for $n$ are uniform for common
exponential bounds. In the forward estimate we may reduce the decay
exponent to any smaller positive value below $1/2$.
\end{lemma}
\begin{proof}
The logarithmic cells with endpoints $\log((X_l\pm1/2)/N)$ partition
the half-line. Their lengths are $\omega_l+O(\omega_l^3)$ and their
centers differ from $t_l$ by $O(\omega_l^2)$. For the integrand
$k(t_j-z)u(z)$ the quadrature error on cell $l\ne j$ is at most
$C_2\omega_l^3 e^{-\eta' (t_l+|t_j-t_l|)}$ for
$0<\eta'<\min(\eta,1/2)$. On the single cell $l=j$ Lipschitz continuity
gives $C_2\omega_j^2e^{-\eta't_j}$. The sum is
$O(N^{-2}e^{-\eta't_j/2})$ before multiplication by $\sqrt{\omega_j}$.
The first assertion follows from Lemma~\ref{tail}. The same quadrature
without the corner gives
\begin{equation}\label{pairing}
 \langle S_Nu,S_Nv_1\rangle=\langle u,v_1\rangle+O(N^{-2})
\end{equation}
for two functions with exponential bounds.

Both $K$ and $K_n$ have a common strictly positive lower bound.
The inverse $K_n^{-1}$ is uniformly bounded in the weighted space
as well, by the commutator estimate in the proof of Lemma~\ref{tail}
applied to $m$ and the identity
$[X,K_n^{-1}]=-K_n^{-1}[X,K_n]K_n^{-1}$ on the tail.
One can first truncate the weight and then use Fatou's lemma.

For $z=K^{-1}u$ the exponential bounds persist, possibly with a smaller
exponent. In fact, conjugation of $K$ by multiplication by
$e^{\delta\min(t,L)}$ changes it in norm by at most
$\int_\R |k(t)|(e^{\delta|t|}-1)\dd t=o(1)$ as $\delta\downarrow0$,
uniformly in the truncation height $L$ and in $a$, by the common
exponential bound. Both compressions have the same positive lower
bound $\inf_{a,x}m_a(x)$ by Plancherel and the spectral representation.
Choose $\delta<\min(\eta,1/2)$ so that the norm change is less
than half the lower bound of $K$. Writing $W_L=e^{\delta\min(t,L)}$
gives $\|W_Lz\|_2\le 2\|K^{-1}\|\|e^{\delta t}u\|_2$.
Monotone convergence yields $e^{\delta t}z\in L^2$.
For the ordinary derivatives $k^{(j)}$ off zero, $0\le j\le2$,
\[
 e^{\delta t}|(k^{(j)}*z)(t)|
 \le \|e^{\delta|\cdot|}k^{(j)}\|_2\,\|e^{\delta\cdot}z\|_2 .
\]
These convolutions are continuous by continuity of translation in $L^2$.
The equation $z=u-k*z$, with zero extension in the convolution, now
gives exponential pointwise bounds by Cauchy--Schwarz. Differentiating
once and twice gives the derivative bounds. In the second derivative
the jump of $k'$ contributes a multiple of $z(t)$, and at zero we
take right limits. Applying the first estimate to $z$ and multiplying
by $K_n^{-1}$ proves the second.
\end{proof}

\subsubsection{A scalar Schur complement}
Write $\ell=\log((N+1)/N)$ and $z=Q_{n+1}m e_n$.
Since $K_n^{-1}$ is the Schur complement of $P_n hP_n$ in $h$,
two block eliminations give
\begin{equation}\label{pivot}
 \frac{F_{n+1}}{F_n}=(K_n^{-1})_{nn}
 =\big[(K_n)_{nn}-\langle z,K_{n+1}^{-1}z\rangle\big]^{-1}.
\end{equation}
Put $k_d(t)=k(t+d)$ for $t\ge0$, where
$d=\log((N+1)/X_n)=\ell/2+O(N^{-2})$. The new left endpoint for
the remaining tail is $N+1$. By \eqref{column},
\[
 (K_n)_{nn}=1+\omega_n k(0)+O(N^{-3}),\qquad
 z=\sqrt{\omega_n}\left[S_{N+1}k_d+O_{\ell^2}(N^{-2})\right].
\]
As $\omega_n=\ell+O(N^{-3})$, Lemma~\ref{inverse} and \eqref{pairing} imply
\begin{equation}\label{ratio}
 \frac{F_n}{F_{n+1}}=
 1+\ell\big[k(0)-\langle k_d,K^{-1}k_d\rangle\big]+O(N^{-3}).
\end{equation}
The bounds used here are uniform in $0\le d\le1$.

Set $p=K^{-1}k_0$ and $r=p(0)$. Evaluation of $Kp=k_0$ at zero
gives $k(0)-\langle k_0,p\rangle=r$. Differentiate the same equation
in its output variable and pair with $p$. Since $k'$ is odd,
\[
 \langle k'_0,p\rangle=\int_0^\infty p'(t)p(t)\dd t+
 \iint_{(0,\infty)^2}k'(t-u)p(u)p(t)\dd u\dd t=-\frac{r^2}{2}.
\]
All integrals converge absolutely by the preceding lemma.
Using $k_d=k_0+dk'_0+O_{L^2}(d^2)$ and self-adjointness in
\eqref{ratio} gives
\[
 \frac{F_n}{F_{n+1}}=1+r\ell+\frac{r^2\ell^2}{2}+O(N^{-3}),
 \qquad
 \log F_{n+1}-\log F_n=-r\ell+O(N^{-3}).
\]
Thus the quadratic term cancels in the logarithm. The sequence
$\log F_n+r\log N$ has a finite limit with error $O(N^{-2})$
by summation from $n$ to infinity. Comparing with \eqref{pos0} gives
$-r=v_0$ and
\begin{equation}\label{positive}
 F_n=N^{v_0}e^{L_*+J_b}(1+O(N^{-2})).
\end{equation}

The summands in the tail are bounded by a common constant times
$(j+\sigma)^{-3}$. Thus the error is uniform even though the limit
was identified for each $a$ separately.

\subsection{Two weights and the moving evaluation functional}
Let $u(t)=e^{-ct}$ on $t\ge0$. Write $z_0=K^{-1}u$ for the current
symbol, so $z_0$ depends on $a$.
Uniform evaluation requires additional control. Use the norm
$\|u\|_{w^2}=\|(1+t_j)^2u_j\|_{\ell^2}$. We claim that
\begin{equation}\label{criticalvector}
 N^{1/2}K_n^{-1}Q_ns=S_Nz_0+O_{w^2}(N^{-2}),\qquad
 z_0=K^{-1}(e^{-ct}).
\end{equation}
Here $K$ and $K_n$ refer to the present $m=1/h$.
We detail the changes needed in Lemmas~\ref{tail} and \ref{inverse}.
For the pointwise remainder in Lemma~\ref{tail}, conjugation by $w^2$
leaves decay $(1+|t_j-t_l|)^{-3}$, still summable against the grid
weights. The quadrature bounds decay exponentially, so their weighted
norms have the same order.

For the discarded high frequencies and the inverse bound use the
truncated diagonal $X=\operatorname{diag}(\min(\log X_j,T))$ and
$\mathrm{ad}_X A=[X,A]$. For $r=1,2$, the dyadic Schur argument of
Lemma~\ref{tail} bounds $\|\mathrm{ad}_X^r R_\alpha\|$ uniformly in
$T$, since $\sum_{k\ge0}(1+k)^r2^{-k/2}<\infty$. Applying Duhamel's
formula twice bounds the first and second commutators of
$e^{isR_\alpha}$ by $C_1(|s|+s^2)$. A compactly supported $C^4$
extension and Fourier inversion hence bound both commutators of
$U(R_\alpha)$ by $C_2\|U\|_{C^4[0,4]}$. The omitted symbol in
Lemma~\ref{tail} has this norm smaller than every power of $N^{-1}$,
by the same chain rule argument. Compression commutes with the
diagonal. For $A=K_n$ the inverse identity for the first commutator
and
\[
 \mathrm{ad}_X^2(A^{-1})=
 2A^{-1}[X,A]A^{-1}[X,A]A^{-1}
 -A^{-1}(\mathrm{ad}_X^2 A)A^{-1}
\]
give uniform bounds by strict positivity. On the tail put
$W=X+(1-\log N)I$ with $T\ge\log N$. Then $W\ge I$ and
$W^2A=AW^2+2[X,A]W+\mathrm{ad}_X^2 A$ for every bounded $A$.
Passing to the limit proves the required weighted estimates.
Finally the approximation $N^{1/2}Q_ns=S_N(e^{-ct})+O_{w^2}(N^{-2})$
follows from $s_j=X_j^{-1}+O(X_j^{-3})$ by summation. Applying
the weighted version of \eqref{quad} proves \eqref{criticalvector}.

\begin{lemma}\label{moving}
Extend $z_0$ by zero to negative arguments. Uniformly for $0\le a\le a_0$,
\begin{equation}\label{end}
 \sqrt N\,h(a)r_n(a^2)
 =2\Re\{B_\alpha(a)e^{iaL}\widehat z_0(a)\}+O(N^{-2}M).
\end{equation}
\end{lemma}
\begin{proof}
For $b>0$, $B_\alpha(a)=\nu_b/(ia)+O(1)$ with
$\nu_b=\Gamma(\alpha)/(2\pi\Gamma(b))>0$. For $b=0$ it extends
regularly with value $1/(2\sqrt\pi)$. Hence the real function
$\Phi(t)=2\Re(B_\alpha(a)e^{ia(L+t)})$ satisfies
\[
 |\Phi(t)|\le C_1(M+t),\qquad |\Phi'(t)|+|\Phi''(t)|\le C_1,\quad t\ge0,
\]
using $|\sin(a(L+t))|/a\le\min(L+t,1/a)$.
Since $E_j(0)$ is real, its contribution in \eqref{wave} after
multiplication by $\sqrt{X_j}$ equals $E_j(0)\Phi(t_j)$.
The remaining error has size at most
$2|B_\alpha(a)|a\sup_{[0,a]}|E'_j|=O(X_j^{-2})$. Thus
\begin{equation}\label{dual}
 \sqrt{X_j}\,q_j(a^2)=\Phi(t_j)+O(X_j^{-2}(M+t_j)),\qquad
 \sum_{j\ge n}\frac{|q_j(a^2)|^2}{(1+t_j)^4}=O(M^2).
\end{equation}
The sum follows by comparison with $\int_0^\infty(1+t)^{-2}\dd t$.
In fact at $b>0,a=0$ the first expression is
$2\nu_b\log X_j+O(1)$ as $j\to\infty$, so a denominator
$(1+t_j)^2$ would give a divergent sum.

For fixed symbol parameter $a$, apply \eqref{dual} with the polynomial
argument replaced by $x^2$ on any compact frequency interval, bounding
$M$ there by $1+L$. By Cauchy--Schwarz and \eqref{criticalvector}
the series in \eqref{rankform} converges uniformly there for each
large $n$. Its continuous sum equals $hr_n$ by equality in $L^2$ and
full support, including zero by continuity. We may now set $x=a$.
The vector remainder costs $O(MN^{-2})$ by duality.
The wave remainder costs at most
$C_2\sum_{j\ge n}\omega_j X_j^{-2}(M+t_j)|z_0(t_j)|=O(MN^{-2})$.
Finally $z_0\Phi/M$ has common exponential bounds through order two.
The cell estimate used in \eqref{quad} therefore replaces
$\sum\omega_j z_0(t_j)\Phi(t_j)$ by $\int_0^\infty z_0\Phi\dd t$
with the same error. This proves \eqref{end} since $z_0$ is real.
\end{proof}

To evaluate the transform, define
\[
 h_\pm(x)=\exp\left(\int_{\pm t>0}v(t)e^{ixt}\dd t\right).
\]
The corresponding convolution kernels and those of their inverses are
supported on the indicated half-lines by the convolution exponential
series. They include a unit atom. On the real axis $h=h_+h_-$.
If $P_+$ denotes restriction followed by zero extension, then on its
range $K$ factors as the compression of $1/h_-$ times the compression of
$1/h_+$. This follows because $1/h_+$ preserves the positive half-line.
Each compressed factor is inverted by compressing its reciprocal,
by one-sided support. Thus $K^{-1}$ applies first the compressed
multiplier $h_-$ and then $h_+$. The first sends $u$ to
$h_-(-ic)u$, since its kernel is supported on the negative half-line.
It follows that
\[
 \widehat z_0(a)=\frac{h_-(-ic)h_+(a)}{c-ia}.
\]
\subsection{Completion of the uniform estimate}
Inserting \eqref{end} and \eqref{positive} into \eqref{rankform}
uses $v_0-1/2=\kappa$. The sum of waves in \eqref{end} is $O(M)$
by its integral representation, so the relative error of $F_n$
costs $O(N^{-2}M)$ after scaling. The complex coefficient is
\[
 e^{L_*+J_b}\frac{\Delta_a B_\alpha(a)\widehat z_0(a)}{h(a)}
 =e^{L_*+J_b}(c+ia)B_\alpha(a)\frac{h_-(-ic)}{h_-(a)}
 =\CalC_\alpha(ia)
\]
by \eqref{bridgeeq}. This proves \eqref{two}, including zero.

In the notation of \cite[Sections 1 and 6]{Z} this gives
$2\CalC_\alpha(ia)=A_\alpha e^{i\theta_\alpha}$ for $a>0$.
For example, at $b=0$ duplication gives
$B_{1/2}(a)=2^{2ia-1}/\Gamma(c+ia)$. Taking the continuous argument
in \eqref{bridgeeq} yields the phase identity
\[
 \vartheta(a)=a\log4-\Im\log\Gamma(c+ia)+\arctan(2a)
       +\int_0^\infty v(t)\sin(at)\dd t .
\]
Both sides vanish at zero, fixing the multiple of $2\pi$.

Independently of the normalization of $F_n$, directly from \eqref{end}, for $0<a\le a_0$,
\begin{equation}\label{cosine}
 \frac{\sqrt N\,h(a)r_n(a^2)}{2|B_\alpha(a)\widehat z_0(a)|}
 =\cos(La+\theta_\alpha(a))+O(N^{-2}).
\end{equation}
Indeed the two exponential factors in $\widehat z_0$ are bounded
above and away from zero by the common $L^1$ bound on $v$.
The gamma quotient has no zeros for $a>0$, so the denominator
is bounded below by a positive constant times $M$. At $b>0$ this
normalization creates a zero in the limit $a\downarrow0$ for each
fixed $n$. We will count roots using the original determinant.

For \eqref{below} take the positive symbol $1-\cos(\pi d)\sech(\pi x)$
at the specified $d$. Its logarithm is smooth in $u$ and vanishes at
$u=0$. For real $0<d<2$ the sine product for the numerator
$\cosh(\pi x)-\cos(\pi d)$ gives heights $2j+d,2j+2-d$, $j\ge0$.
As in the derivation of \eqref{v}, subtracting the denominator gives
\[
 t w(t)=\frac{e^{-t/2}}{1-e^{-t}}-
 \frac{e^{-dt}+e^{-(2-d)t}}{1-e^{-2t}}=t w_d(t).
\]
For $0<\Re d<2$ the symbol never vanishes on the real axis, since
$\cos(\pi d)$ does not belong to $[1,\infty)$ there. Its logarithm
continued from $d=1/2$ decays exponentially in $|x|$ locally uniformly
in $d$, so the transform identity continues throughout the strip.
The resulting $w_d$ meets the conditions of Theorem~\ref{pos} in its
general form. Lemma~\ref{mel} gives \eqref{below} since $N/n\to1$.
This completes the proof of Theorem~\ref{uniform}.

\section{The critical transition}\label{transition}
Put $\psi=\Gamma'/\Gamma$ and define
\[
 (\delta,\ell_\alpha,K_\alpha)=
 \begin{cases}
 (0,7\log 2-\psi(b),\mathcal E_\alpha(0)/(\pi\Gamma(b))),& b>0,\\
 (1/2,7\log 2+\gamma,\mathcal E_\alpha(0)/\pi),&b=0 .
 \end{cases}
 \qquad L_\alpha=L+\ell_\alpha .
\]
In particular $K_\alpha>0$. Since $\psi(1/2)=-\gamma-2\log2$
and $\mathcal E_\alpha$ is even, logarithmic differentiation of
\eqref{Barnes} after removing the pole gives
\[
 \CalC_\alpha(d)=K_\alpha d^{2\delta-1}
 (1+\ell_\alpha d+O(d^2)).
\]
In \eqref{two} the pole has purely imaginary principal part on $d=ia$.
Taking the joint limit gives
\begin{equation}\label{crit}
 N^{3/8}D_n(\alpha,1)=2K_\alpha L_\alpha^{1-2\delta}(1+O(N^{-2})).
\end{equation}
At $\alpha=1/2$ the two branches coincide at zero. Comparison of
\eqref{crit} with the same determinant in \cite[Section 7.3]{Z}
identifies its constant by uniqueness of the scaled limit:
\[
 2\CalC_{1/2}(0)=2K_{1/2}=C_0
 =\frac{2^{3/4}\pi^{3/2}\exp(\tfrac92\zeta'(-1))}{\Gamma(1/4)^2}
 \approx 0.3384141012173800094 .
\]
Here the explicit evaluation on the right is from \cite{Z}.
By Gebert and Poplavskyi \cite[Theorem 1.1]{GP}, $D_n(1/2,1)$
is the probability that the upper left $2n$ by $2n$ block of a
Haar orthogonal matrix of order $2n+1$ has no real eigenvalues.
Thus $C_0$ corresponds to the half-size $n$.
\begin{corollary}\label{limits}
Write $R_n(a)=D_n(\alpha,\cosh(\pi a))/D_n(\alpha,1)$ and
$\sinc x=\sin(x)/x$ with $\sinc 0=1$. Uniformly on $0\le x\le X$
for every fixed $X$,
\[
 R_n(x/L)=
 \begin{cases}
 \sinc x+L^{-1}\{x\sin x/2+\ell_\alpha(\cos x-\sinc x)\},& b>0,\\
 \cos x+L^{-1}\{x^2\cos x/2-\ell_\alpha x\sin x\},&b=0
 \end{cases}
 +O_X(L^{-2}).
\]
With $f_b(x)=\sinc x$ for $b>0$ and $f_0(x)=\cos x$,
\begin{equation}\label{effective}
 e^{-x^2 L/(2L_\alpha^2)}R_n(x/L_\alpha)=f_b(x)+O_X(L^{-2}).
\end{equation}
\end{corollary}
\begin{proof}
After removing $2K_\alpha$, the main term on the right of \eqref{two}
is $\sin(aL)/a+\ell_\alpha\cos(aL)+O(a)$ for $b>0$,
and $\cos(aL)-\ell_\alpha a\sin(aL)+O(a^2)$ for $b=0$.
Divide by $L_\alpha^{1-2\delta}$ and restore $e^{a^2 L/2}$.
The normalized operator error is $O_X(N^{-2})$ by \eqref{crit}.
At $a=x/L$ expand the exponential to first order. At $a=x/L_\alpha$
absorb the linear term by writing
$1+i\ell_\alpha a+O(a^2)=e^{i\ell_\alpha a}(1+O(a^2))$.
This yields both assertions uniformly, with continuity at zero.
\end{proof}

\section{Counting and locating the roots}\label{zeros}
Let $\Phi_n(a)=La+\theta_\alpha(a)$, $\tau_k=(k-1/2)\pi$ and
$\rho_k=(k-\delta)\pi$. Then $\Phi_n(0)=(\delta-1/2)\pi$.
For fixed $A>0$ choose $B=\pi A+2$ and put $m=\lfloor AL\rfloor$.
On $[0,B]$, \eqref{phase} gives $\Phi_n'=L+O_{\alpha,A}(1)\ge L/2$
for large $n$. Since $\Phi_n(B)>\tau_m+\pi/2$, the centers
$u_k=\Phi_n^{-1}(\tau_k)$ exist for $1\le k\le m$, and
$u_k=\pi k/L+O_{\alpha,A}(1/L)$. For any fixed $a_0>\pi A$
they lie in $(0,a_0)$ for large $n$, with uniqueness there by the
same derivative argument on $[0,a_0]$. For the
error estimates use a separate endpoint $\pi A+1$, keeping $B$ for root counting. The roots for
that endpoint and for $a_0$ coincide by uniqueness on the interval
with endpoint $\max(\pi A+1,a_0)$. Hence $a_0$ can affect the lower
cutoff for $n$ but need not enter the error constants.

\begin{lemma}[Uniform root count]\label{count}
For large $n$ each of the $m$ phase intervals
\[
 I_k=\{a\in[0,B]:|\Phi_n(a)-\tau_k|\le\pi/4\},
 \qquad 1\le k\le m,
\]
contains exactly one zero of $D_n(\alpha,\cosh\pi a)$, counted
with multiplicity. There are no other zeros from zero through
$\Phi_n^{-1}(\tau_m+\pi/2)$.
\end{lemma}
\begin{proof}
Put $p=1-2\delta\in\{0,1\}$ and define
\[
 U_n(a)=a^p e^{-La^2/2}N^{3/8}D_n(\alpha,\cosh\pi a),
 \qquad H(a)=2a^p|\CalC_\alpha(ia)|.
\]
Use continuous values at zero. By \eqref{Barnes} and Section~\ref{transition},
$H$ is positive and continuous on $[0,B]$, with $H(0)=2K_\alpha$.
Since $a^p M$ is bounded uniformly, \eqref{two} gives
\begin{equation}\label{flat}
 U_n(a)=H(a)\cos\Phi_n(a)+O_{\alpha,A}(N^{-2})
 \quad(0\le a\le B).
\end{equation}
For $p=1$ there is one known artificial zero at zero, since
$D_n(\alpha,1)>0$. In this case include the additional center
$u_0=0$ with $\tau_0=-\pi/2$ and the corresponding one-sided $I_0$.
For $p=0$ there is no extra interval.

At the endpoints of each $I_k$, $k\ge1$, the signs are opposite.
Outside the indicated intervals up to the stated cutoff,
$|\cos\Phi_n|\ge1/\sqrt2$. Thus all required intervals contain a
zero, and every zero $r$ of $U_n$ in any such interval satisfies
\begin{equation}\label{thin}
 |\Phi_n(r)-\tau_k|\le C_{\alpha,A}N^{-2},\qquad
 |r-u_k|\le 2C_{\alpha,A}N^{-2}/L .
\end{equation}
Indeed $|\sin v|\ge2|v|/\pi$ for $|v|\le\pi/2$ and $\Phi_n'\ge L/2$.

For uniqueness use the exact product
\[
 U_n(a)=N^{3/8}D_n(\alpha,1)a^p e^{-La^2/2}
 \prod_{j=1}^n
 \frac{\sinh(\frac\pi2(a_{j,n}-a))\sinh(\frac\pi2(a_{j,n}+a))}
 {\sinh^2(\frac\pi2 a_{j,n})}.
\]
Set $h=\pi/6$, $x_j=u_k+jh/L$ for $j=1,2,3$.
Set $T=\max_{[0,B]}|\theta_\alpha|$ and $D=\max_{[0,B]}|\theta_\alpha'|$.
Even for the last center, $x_3\le\pi A+(T+\pi/2)/L<B$ for large $n$.
For every center, including $u_0$ when present, we have
\[
 \sup_{h\le s\le3h}
 |\Phi_n(u_k+s/L)-\tau_k-s|\le 3hD/L.
\]
Thus $|\cos\Phi_n|\ge\sin(\pi/12)$ on $[x_1,x_3]$ for large $n$.
By \eqref{flat} and $\min_{[0,B]}H>0$, this interval is zero-free.
By uniform continuity and the positive minimum of $H$,
\[
 \frac{|U_n(x_2)|^2}{|U_n(x_1)U_n(x_3)|}
 =\frac{\sin^2(2h)}{\sin h\sin(3h)}+o(1)=\frac32+o(1)
\]
uniformly over all centers. Each factor of the product contributes
at least one to this ratio by concavity of its log modulus on the
interval: $(\log|\sinh y|)''=-1/\sinh^2 y$, and $\log a$ and
$-La^2/2$ are concave there. For a positive zero $r\in I_k$ its minus factor
contributes
\[
 \frac{\sinh^2(\frac\pi2(x_2-r))}
 {|\sinh(\frac\pi2(x_1-r))\sinh(\frac\pi2(x_3-r))|}
 =\frac43+o(1),
\]
since $L(x_j-r)=jh+O(N^{-2})$ by \eqref{thin}.
The artificial factor $a$ at $u_0=0$ contributes exactly $4/3$.
Every unselected factor contributes at least one exactly, so there is no accumulation of errors. Two zeros, including multiplicities, would therefore force a ratio
at least $16/9+o(1)$, contradicting $3/2<16/9$.
In particular $I_0$, when present, contains only the artificial zero.
Removing it proves the assertion. Equivalently, for all sufficiently
large $n$ the full ratio is at most $8/5$, whereas each selected
factor contributes at least $13/10$. Since $(13/10)^2>8/5$, these
fixed bounds suffice for the same contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The map $a\mapsto\pi\sech(\pi a)$ is strictly decreasing with nonzero
derivative for $a>0$. Lemma~\ref{count} therefore identifies the zero
in $I_k$ with $a_{k,n}$ in the required order, including simplicity.
Equation \eqref{thin} gives the first estimate with $u_k=\widehat a_{k,n}$.
Since $\Phi_n(u_k)-\Phi_n(0)=\rho_k$, both $u_k$ and $a_{k,n}$ are
$O_{\alpha,A}(k/L)$. The derivative of $\pi\sech(\pi a)$ has modulus
at most $\pi^3 a$ for $a\ge0$, giving \eqref{est}.
\end{proof}

For fixed $k$, expanding $\Phi_n$ at zero now gives
$L_\alpha a_{k,n}\to\rho_k$. Thus the two limiting grids agree
with the zeros of the functions in \eqref{effective}. More generally,
if $k/L\to t>0$, then $a_{k,n}\to\pi t$ and
$\lambda_{k,n}\to\pi\sech(\pi^2 t)$, by the estimate for $u_k$.
The constants here give no control when $k/L$ is unbounded.

\section{The inverse-logarithmic expansion}\label{expansion}
\begin{corollary}
For fixed $k$ put $\rho=\rho_k$ and
\[
 \eta_\alpha=
 \begin{cases}
 -4\zeta(3)+\psi''(b)/6,&b>0,\\
 -13\zeta(3)/3,&b=0.
 \end{cases}
\]
Then
\begin{align*}
 a_{k,n}&=\frac{\rho}{L_\alpha}-\frac{\eta_\alpha\rho^3}{L_\alpha^4}
 +O(L^{-6}),\\
 \lambda_{k,n}&=\pi-\frac{\pi^3\rho^2}{2L_\alpha^2}
 +\frac{5\pi^5\rho^4}{24L_\alpha^4}
 +\frac{\pi^3\eta_\alpha\rho^4}{L_\alpha^5}+O(L^{-6}).
\end{align*}
\end{corollary}
\begin{proof}
In \eqref{phase} use
$\Im\log\Gamma(u+ia)=a\psi(u)-a^3\psi''(u)/6+O_u(a^5)$
and $\psi''(u)=-2\sum_{m\ge0}(m+u)^{-3}$ for $u>0$.
This gives $\theta_\alpha(a)=\theta_\alpha(0)+\ell_\alpha a+
\eta_\alpha a^3+O(a^5)$. Substitution of the two displayed terms
for $a_{k,n}$ leaves phase residual $O(L^{-5})$.
The derivative bound and Theorem~\ref{main} give the first formula.
Expansion of $\sech z=1-z^2/2+5z^4/24+O(z^6)$ gives the second.
\end{proof}
For $\alpha=1$, $\ell_1=\gamma+9\log2$ and $\eta_1=-19\zeta(3)/3$.
At $n=3200$, $k=2$ the phase solution is about $0.45451$.
The nearest singularities in the Taylor expansion of the phase
are at $\pm i/2$ from the half-integer gamma factors in \eqref{ordinary}.
One should not expect a short truncation to be accurate at this size.

\clearpage
\section{Numerical rank and low-rank approximation}\label{ranksec}
For a fixed relative tolerance $0<\varepsilon<1$ define
\[
 r_\varepsilon(n)=\min\{\operatorname{rank} R:
 \|H_{n,\alpha}-R\|_2\le\varepsilon\|H_{n,\alpha}\|_2\},
\]
where $R$ ranges over real $n\times n$ matrices and $\|\cdot\|_2$ denotes the spectral norm. Positivity gives
\begin{equation}\label{rankcount}
 r_\varepsilon(n)=\#\{j:\lambda_{j,n}>\varepsilon\lambda_{1,n}\}.
\end{equation}
Indeed, retaining the first $r$ eigenvectors gives error $\lambda_{r+1,n}$
for $r<n$. The kernel of any matrix of rank at most $r$ intersects
the span of the first $r+1$ eigenvectors nontrivially, giving the
reverse bound by testing a unit vector. Equality at the threshold
does not contribute to the count.

Only the first phase root is needed. Define
\begin{align}
 g_\varepsilon(u)&=\frac1\pi\arcosh\left(\frac{\cosh(\pi u)}{\varepsilon}\right),
 &a_*&=g_\varepsilon(0),\nonumber\\
 \widehat t_n&=g_\varepsilon(\widehat a_{1,n}),
 &\Xi_n&=\frac{L\widehat t_n+\theta_\alpha(\widehat t_n)}{\pi}
             +\frac12 .\label{rankphase}
\end{align}
For $\alpha=1$, $\Xi_n$ is the left side of \eqref{ordinary}
evaluated at $\widehat t_n$, divided by $\pi$.
Thus evaluating the prediction requires no matrix construction.

\begin{theorem}[Relative numerical rank]\label{ranktheorem}
For fixed $\alpha\ge1/2$ and $0<\varepsilon<1$ there is a constant
$C=C(\alpha,\varepsilon)>0$ such that, for all sufficiently large $n$,
\begin{equation}\label{rankbracket}
 \lfloor \Xi_n-CN^{-2}\rfloor\ \le\ r_\varepsilon(n)\
 \le\ \lfloor \Xi_n+CN^{-2}\rfloor .
\end{equation}
In particular $r_\varepsilon(n)=\lfloor \Xi_n\rfloor$ whenever
$\operatorname{dist}(\Xi_n,\mathbb Z)>CN^{-2}$, and
\begin{equation}\label{rankgrowth}
 r_\varepsilon(n)=\frac{\arcosh(1/\varepsilon)}{\pi^2}\log N
 +O_{\alpha,\varepsilon}(1).
\end{equation}
\end{theorem}
\begin{proof}
Let $t_n=g_\varepsilon(a_{1,n})$. Equation \eqref{rankcount} counts
precisely the $a_{j,n}<t_n$. By Theorem~\ref{main}, both first
frequencies are $O(1/L)$ and their difference is $O(N^{-2}/L)$.
Since $g_\varepsilon$ is smooth and even near zero, its derivative
is $O_\varepsilon(|u|)$ there. Consequently
\[
 |t_n-a_*|+|\widehat t_n-a_*|=O(L^{-2}),\qquad
 |t_n-\widehat t_n|=O(N^{-2}L^{-2}),
\]
\[
 \Xi_n=\frac{a_*L+\theta_\alpha(a_*)}{\pi}+\frac12+O(L^{-1}).
\]
Here and below constants in this proof may depend on $\alpha,\varepsilon$.
Choose $A>a_*/\pi$ once and put $m=\lfloor AL\rfloor$.
By Section~\ref{zeros}, $a_{m,n}\to\pi A>a_*$, so no larger index
can contribute. On a common compact interval containing the relevant
frequencies, $\Phi_n'=L+O(1)>0$. For all $1\le j\le m$, \eqref{thin}
and the estimate for $t_n-\widehat t_n$ give
\[
 \frac{\Phi_n(a_{j,n})-\Phi_n(t_n)}{\pi}
 =j-\Xi_n+e_{j,n},\qquad |e_{j,n}|\le C_1 N^{-2}.
\]
Choose $C>C_1$. For $j\le \Xi_n-CN^{-2}$ we have $a_{j,n}<t_n$,
while $j>\Xi_n+CN^{-2}$ implies $a_{j,n}>t_n$.
Both bounds lie in $(0,m)$ for large $n$. This proves
\eqref{rankbracket}, including the case of a threshold eigenvalue.
The expansion of $\Xi_n$ gives \eqref{rankgrowth}.
\end{proof}

\newpage\begin{corollary}[Exceptional sizes]\label{rare}
For each fixed $\alpha,\varepsilon$ as above, the number of integers
$n\le X$ for which the prediction $\lfloor \Xi_n\rfloor$ fails is
$O_{\alpha,\varepsilon}(\log X)$ as $X\to\infty$.
The prediction may be assigned arbitrarily for the finitely many
initial sizes where the small phase root has not been defined.
\end{corollary}
\begin{proof}
Use a real variable $y$ in place of $L$ and denote the small
positive solution of $yu+\theta_\alpha(u)=\pi/2$ by $u(y)$.
For all sufficiently large $y$ it is unique on $[0,1]$ and smooth,
with $u=O(y^{-1})$. Implicit differentiation gives
\[
 u'(y)=-\frac{u(y)}{y+\theta_\alpha'(u(y))}=O(y^{-2}).
\]
Thus $v(y)=g_\varepsilon(u(y))=a_*+O(y^{-2})$ has
$v'(y)=O(y^{-3})$. Define
$\Xi(y)=(yv(y)+\theta_\alpha(v(y)))/\pi+1/2$, so $\Xi_n=\Xi(\log N)$.
Then
\[
 \Xi'(y)=\frac{v(y)+(y+\theta_\alpha'(v(y)))v'(y)}{\pi}
       =a_*/\pi+O(y^{-2}).
\]
As $a_*>0$ and $\log(1+1/N)\sim 1/N$, we have $\Xi_{n+1}-\Xi_n\ge c_*/N$ for some $c_*>0$
and all large $n$. Two such indices $n<n'$ cannot both be within
their respective $CN^{-2}$ phase tolerances of the same integer:
the separation is at least $c_*/N$, whereas the sum of the tolerances
is at most $2C/N^2$. Only $O(\log X)$ integers can lie within these tolerances up to size
$X$, by the expansion of $\Xi_n$. Apply \eqref{rankbracket}.
\end{proof}

\paragraph{Comparison with an upper bound.}
For the ordinary Hilbert matrix, Beckermann and Townsend
\cite[Eq.~(4.8) in the preprint]{BTound} prove
\[
 \frac{\sigma_{j+1}(H_{n,1})}{\sigma_1(H_{n,1})}
 \le 4\exp\left(-\frac{\pi^2 j}{\log(8n-4)}\right),
 \qquad 1\le j<n.
\]
In particular, with $\lceil\cdot\rceil$ denoting rounding up,
\begin{equation}\label{btbound}
 r_\varepsilon(n)\le B_n(\varepsilon):=
 \left\lceil\frac{\log(8n-4)\log(4/\varepsilon)}{\pi^2}\right\rceil .
\end{equation}
This is an explicit finite-size guarantee. Our constant in
\eqref{rankbracket} is not effective here. The leading coefficient
in \eqref{rankgrowth} also follows by squeezing the moving threshold
in Widom's law using $\lambda_{1,n}\to\pi$. The phase specifies the
bounded correction before rounding. In particular,
\[
 B_n(\varepsilon)-r_\varepsilon(n)
 =\frac{\log n}{\pi^2}
 \log\left(\frac{4}{1+\sqrt{1-\varepsilon^2}}\right)
 +O_\varepsilon(1).
\]
This comparison is for fixed tolerance. It implies neither optimality
of the constant $8$ inside the logarithm nor uniformity as
$\varepsilon\downarrow0$ with $n$.

\clearpage\section{Numerical comparison}
The accompanying script \texttt{anc/check.py} solves \eqref{rule}
with 48-decimal-digit working precision using a continuous log gamma.
It computes the two largest eigenvalues directly by the real symmetric
eigensolver \texttt{scipy.linalg.eigvalsh} in double precision.
The table reports absolute differences before rounding the displayed
eigenvalues. The file \texttt{anc/eigenvalues.csv} includes the same
comparisons at $n=200,800$. These computations illustrate the rule
and give no certified error bounds.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
$\alpha$ & $k$ & Direct, $n=3200$ & Phase prediction & Absolute difference\\
\midrule
0.5 & 1 & 2.940850268598 & 2.940850268311 & $2.876\times10^{-10}$\\
0.5 & 2 & 1.821339329187 & 1.821339327919 & $1.268\times10^{-9}$\\
1 & 1 & 2.536833092029 & 2.536833091215 & $8.136\times10^{-10}$\\
1 & 2 & 1.424858100454 & 1.424858098994 & $1.461\times10^{-9}$\\
2 & 1 & 2.376974869533 & 2.376974868999 & $5.341\times10^{-10}$\\
2 & 2 & 1.179083063551 & 1.179083062973 & $5.778\times10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Evaluation near zero.}
As a separate check, \texttt{anc/threshold.py} computes direct
determinants with 65-decimal-digit working precision at
$n=16,32,64$, $\alpha=1/2,1,2$ and $a=0,10^{-12},0.1$.
It evaluates the coefficient by \eqref{even}--\eqref{Barnes} at
positive frequencies and uses \eqref{crit} at zero. Denote by $A_n(a)$
the leading term on the right of \eqref{two}, taken jointly at zero.
The largest observed value of
\[
 \frac{N^2}{M}\left|N^{-\kappa}D_n(\alpha,\cosh(\pi a))-A_n(a)\right|
\]
was approximately $0.009253$. The subtraction is performed before
rounding the output in \texttt{anc/threshold.csv}. In particular,
at $a=10^{-12}$ both the perturbation of $\beta$ from one and the
cancellation of the two conjugate terms require extra precision.

\paragraph{Numerical test below the threshold.}
For $\alpha\in\{1/2,1,2\}$, $d\in\{1/8,1/4,3/8\}$ and
$n\in\{64,256,1024\}$, the largest computed value of
\[
 N^2\left|N^{-\lambda(d)}D_n(\alpha,\cos\pi d)
 -\CalC_\alpha(d)-N^{-2d}\CalC_\alpha(-d)\right|
\]
was approximately $0.01513$ (double-precision Cholesky factorization,
\texttt{anc/below.py}). This is consistent with a second branch and
an $O(N^{-2})$ normalized remainder on these examples.
Equation \eqref{below} proves only the leading equivalent.
The real-frequency error in \eqref{two} cannot be continued
analytically on the basis of that estimate alone.

\paragraph{Growing indices.}
The script \texttt{anc/window.py} compares all $1\le k\le\lceil 2L\rceil$
for $\alpha=1/2,1,2$ and $n=400,800,3200$ (129 comparisons in
\texttt{anc/window.csv}). For $\alpha=1$, $n=3200$, $k=15$, it gives
$\lambda_{15,n}\approx2.0380\cdot10^{-6}$ with an absolute difference
of about $6.1\cdot10^{-13}$ and a relative difference of about
$3.0\cdot10^{-7}$. For small eigenvalues the last digits of these
differences are sensitive to double-precision rounding.

\clearpage
\subsection*{Relative numerical rank}
The script \texttt{anc/rank.py} uses \eqref{rankphase} with 50 decimal
digits of working precision. For each matrix it independently computes
the largest 48 eigenvalues in double precision and checks that the
smallest of these lies below every requested relative cutoff.
The threshold in this direct count uses the computed largest eigenvalue.
The prediction uses only the first phase root.

For $\alpha=1/2,1,2$, $n=100,400,800,1600,3200$ and
$\varepsilon=10^{-q}$ with $q=2,4,6,8,10$, the two integer counts
agreed in all 75 tests. The table shows a subset at $\alpha=1$.
The last column is the upper bound \eqref{btbound}. Predictions use
unrounded values of $\Xi_n$.
\begin{center}
\begin{tabular}{@{}rrrccc@{}}
\toprule
$n$ & $\varepsilon$ & $\Xi_n$ & $\lfloor \Xi_n\rfloor$ & Direct rank & $B_n(\varepsilon)$\\
\midrule
100 & $10^{-2}$ & 4.518583 & 4 & 4 & 5\\
100 & $10^{-6}$ & 9.717554 & 9 & 9 & 11\\
100 & $10^{-10}$ & 14.269344 & 14 & 14 & 17\\
\addlinespace
400 & $10^{-2}$ & 5.256007 & 5 & 5 & 5\\
400 & $10^{-6}$ & 11.756713 & 11 & 11 & 13\\
400 & $10^{-10}$ & 17.605948 & 17 & 17 & 20\\
\addlinespace
1600 & $10^{-2}$ & 5.991907 & 5 & 5 & 6\\
1600 & $10^{-6}$ & 13.792084 & 13 & 13 & 15\\
1600 & $10^{-10}$ & 20.937694 & 20 & 20 & 24\\
\addlinespace
3200 & $10^{-2}$ & 6.359630 & 6 & 6 & 7\\
3200 & $10^{-6}$ & 14.808958 & 14 & 14 & 16\\
3200 & $10^{-10}$ & 22.602480 & 22 & 22 & 26\\
\bottomrule
\end{tabular}
\end{center}
For example, at $n=3200$ and $\varepsilon=10^{-6}$, the phase gives
$\Xi_n=14.8089579167\ldots$. The direct computation gives
\[
 \lambda_{15,n}\approx2.03799\cdot10^{-6}
 <\varepsilon\lambda_{1,n}\approx2.53683\cdot10^{-6}
 <\lambda_{14,n}\approx6.38353\cdot10^{-6}.
\]
Thus the observed rank is 14, while \eqref{btbound} gives 16.
Using an absolute threshold of $10^{-6}$ would answer a different
question. The data in \texttt{anc/rank.csv} include both eigenvalues
bracketing each cutoff. These comparisons do not test exact equality
at a cutoff and cannot certify the rounding rule for every size.

\clearpage
\section*{Formal verification in Lean 4} \noindent\href{https://github.com/sultanzhanakhmetov/hilbert-matrix-lean}{GitHub repository} $\cdot$ \href{https://github.com/sultanzhanakhmetov/hilbert-matrix-lean/tree/9edb28455bd4e56734dc3277444e9c9f4e7f61d4}{Sources for this revision} $\cdot$ \href{https://github.com/sultanzhanakhmetov/hilbert-matrix-lean/blob/9edb28455bd4e56734dc3277444e9c9f4e7f61d4/proofs/Verified18.lean}{Lean entry point}\par
The GitHub repository contains the Lean 4.24.0 project in
\texttt{proofs/}, with entry point \texttt{Verified18}. It includes
the determinant infrastructure used in \cite{Z}. The proof uses
the actual eigenvalues of the symmetric matrix, listed in decreasing
order with multiplicity. Index $i$ in Lean corresponds to $k=i+1$.

\paragraph{Phase and indexing.}
The formal phase uses the integral of
$\Re(\Gamma'/\Gamma)(u+it)$ from $0$ to $a$. Its identification
with the continuous branch is in \texttt{Hilbert18GammaBranch}.
The statement \texttt{UniformAudit.uniform\_quantization} chooses
the error constant before the upper endpoint $a_0$ and asserts
uniqueness for the phase equation alone.
The proof groups frequencies by $\lfloor\Phi_n(a)/\pi\rfloor$ up to
the cutoff $m\pi$. The lemma \texttt{PaperEndpoints.phase\_intervals}
identifies membership in each closed interval of Lemma~\ref{count}
with equality of spectral indices. This also counts multiplicities.
The limit for $k/L\to t>0$ is proved in \texttt{Verified18} as
\texttt{MovingIndex.moving\_limit}.

\medskip
\begingroup\small\raggedright\noindent\begin{tabular}{@{}p{.35\linewidth}p{.60\linewidth}@{}}
\toprule
Result & Selected source modules\\
\midrule
Regularized integrals & \texttt{Hilbert18BelowComplexCoefficient}, \texttt{FullStrip}\\
Uniform determinant & \texttt{Hilbert18FullUniform}\\
Moving evaluation & \texttt{Hilbert18UniformEvaluationStrong}, \texttt{Hilbert18UniformResidual}\\
Fixed $\beta<1$ & \texttt{Hilbert18BarnesBelow}, \texttt{PaperEndpoints}\\
Transition and effective shift & \texttt{Hilbert18TransitionFirstOrder}, \texttt{Hilbert18TransitionEffective}\\
Inverse logarithms & \texttt{Hilbert18InverseFreq}, \texttt{Hilbert18EigenExpansion}\\
Relative rank and exceptions & \texttt{Hilbert18RelativeRankFinal}, \texttt{Hilbert18RankBracket}, \texttt{Hilbert18ActualExceptions}\\
\bottomrule
\end{tabular}\par\endgroup

\paragraph{Conventions and scope.}
The bridge in Lemma~\ref{bridge} is checked after multiplication
by $d$ on the full strip. At $a=0$ the leading term of
\eqref{two} is defined by the joint limit of the two waves.
The rank uses the Euclidean operator norm and a strict eigenvalue
cutoff. The formal development proves the estimates for the symbols
used here. The more general symbol discussion, external probabilistic
interpretation, literature comparisons and numerical illustrations
are outside the scope of this verification. The supplement gives
the exact mathlib revision, build instructions and a correspondence table.

\paragraph{Use of AI.}
OpenAI ChatGPT was used extensively in developing and checking
the mathematical arguments, drafting the manuscript and preparing
the numerical code. ChatGPT also assisted with the Lean formalization
and its verification.

\end{document}